\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D47}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={Exponential lower bounds for approximate monotone span programs},pdfauthor={William Bergamo},
 pdfsubject={Astra Papers 027. Preprint. Partial Lean verification. No peer review.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\newcommand{\repo}{\href{https://github.com/bugduino/astra-papers/tree/main/papers/027-approximate-span-programs}{Study 027 repository}}
\allowdisplaybreaks[1]
\fancypagestyle{opening}{\fancyhead{}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\rk}{rank}
\newcommand{\eps}{\varepsilon}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries\color{ink} Exponential lower bounds for approximate\\[3pt]
monotone span programs\par}
\medskip
{\large William Bergamo}\\[2pt]
Independent Researcher \quad $\cdot$ \quad 3 January 2027\\[2pt]
{\small Preprint v1 \quad $\cdot$ \quad Partial Lean verification \quad $\cdot$ \quad No peer review}
\end{center}
\begin{abstract}
Jeffery asked for a stronger lower bound on approximate monotone span program size and whether monotone phase estimation can always achieve optimal quantum space on monotone functions. For every fixed $0\le\kappa<1$, we give an explicit total monotone function on $N$ bits with an exact linear-size monotone span program over $\mathbb F_2$ that requires size $2^{\Omega(N)}$ over the reals even with approximation. The negative witness maximum is taken over actual negative inputs. The same function admits an exact unitary algorithm in $O(\log^2 N)$ space, while monotone phase estimation requires $\Omega(N)$ space in Jeffery's model. We also obtain a tight linear bound on log approximate size in the number of variables for dense ternary XOR inconsistency. A second family has uniform linear-size monotone circuits and requires approximate real monotone span program size $2^{\Omega(N/\log^4 N)}$. The proof uses two independent sign bits per variable to separate Fourier terms into orthogonal matrix blocks. It retains a norm bound on the error that is lost under entrywise approximation. We also give lower bounds for entrywise approximation alone and show how sharing can change the cost on the same circuit.
\end{abstract}

\section{How far can a span program stretch?}

Give each input bit a list of vectors. When the bit is one, its vectors become available. A monotone span program asks whether the available vectors span a fixed target. Adding vectors can only help. For example, take two equations $u=0$ and $u=1$ over the binary field. Their augmented rows are $(1,0)$ and $(1,1)$. Together they span $(0,1)$, the contradiction $0=1$. Neither does alone. The same test for any list of equations computes inconsistency with just one vector per equation.

The field matters. There are monotone functions for which a change of field makes exact programs exponentially larger \cite{PR18}. Now let a real program use a little of the unavailable space on a positive input. How much of the separation survives? This matters for quantum algorithms because the size of an approximate program controls the space needed by a particular way of using phase estimation.

Jeffery \cite[p.~6]{J} asked for an improvement over $(\log N)^{2-o(1)}$ on the \emph{logarithm} of approximate monotone span program size for an explicit function. She also asked whether monotone phase estimation can always match the space of general algorithms on monotone functions. Remark~5.17 there suggests comparing algorithms for linear equations. We give an exponential size lower bound and a negative answer to the space question.

\begin{theorem}\label{main}
There are two explicit total monotone families on $N$ bits. Each family works simultaneously for every fixed $0\le\kappa<1$ in the model of Section~\ref{model}. For all sufficiently large $N$ the following hold.
\begin{enumerate}
\item Inconsistency of selected binary equations has an exact $\mathbb F_2$ monotone span program of size at most $N$. Every $\kappa$-approximate real monotone span program has size $2^{\Omega(N)}$.
\item A second family has polynomial-time uniform binary monotone circuits of size $O(N)$. Every such approximate real monotone span program has size $2^{\Omega(N/\log^4 N)}$.
\end{enumerate}
\end{theorem}

\newpage
\begin{corollary}\label{quantum}
In the space accounting of \cite[Section~2 and Definitions~5.12--5.13]{J}, the first family has an exact unitary algorithm using $O(\log^2 N)$ space. Every bounded-error monotone phase estimation algorithm uses $\Omega(N)$ space. For the standard $n$-variable $\mathrm{3Xor\text{-}Sat}_n$ on $2n^3$ bits \cite{GKRS}, the corresponding bounds are $O(\log^2 n)$ and $\Omega(n)$. Its log approximate real monotone span program size is $\Theta(n)$ for every fixed $\kappa<1$ in the above range.
\end{corollary}

The exponential scale in part~1 is optimal. A monotone DNF has at most $2^N$ terms. Realize a term of length $k$ by a private path of $k$ differences of consecutive basis vectors, sharing just the start and end across paths. Label the differences by the literals and take the end-to-start difference as target. A complete path telescopes. Otherwise the indicator of the start component separates the target from every available edge. This costs at most $N2^N$ vectors for a nonconstant function.

\paragraph{Where the difficulty lies.}
For each pair of a positive and a negative input, some bit is one on the first and zero on the second. Call this a conflict. An exact program splits the constant matrix of ones into a sum of low-rank matrices, each supported on the conflicts at a single bit \cite{Gal}. Jeffery's witness argument makes the sum approximate. At first this looks like a question about entrywise error. In fact every monotone function admits such an entrywise approximation with total rank $2^{O(\sqrt N)}$ at constant positive error. The witnesses give much more. Their errors are inner products of short vectors, with the same vectors used across all pairs. We use this extra information before passing to any rank ratio.

\paragraph{The proof in outline.}
A system of inconsistent local tests gives a matrix by splitting each underlying bit between two players. Earlier exact lower bounds use a weighted sum of parity characters whose low orders disappear on each violation \cite{RPRC,PR17,PR18,dRM}. Multiplying by the full parity converts this disappearance into a rank upper bound. An approximate sum can destroy the matching lower bound. We add one independent mask bit on each side and project the product back onto the full parity of the row masks. After a second multiplication the error terms occupy mutually orthogonal blocks. We pay for the largest block, even when there are exponentially many. This proves a robust form of the rank argument in Section~\ref{lift}. Sections~\ref{eqs}--\ref{peb} apply it to parity equations and pebbling.

\paragraph{What remains with only entrywise accuracy?}
Sections~\ref{weak}--\ref{tree} treat this weaker question separately. We show how to use a signed distribution with small absolute mass, why changing which positive inputs are tested matters on a shared grid, and which result also permits stable exact summation of weighted words. In particular, the strong bounds in Theorem~\ref{main} cannot follow at fixed positive error from the displayed approximate-rank ratio in \cite[Theorem~5.4]{J} alone. None of these bounds separates unrestricted Boolean complexity classes.

\section{Witnesses and conflicts}\label{model}

Let $f$ be nonconstant and monotone. Write a finite-dimensional real inner product space as an orthogonal sum
\[
 H=H_{\rm true}\oplus H_{\rm false}\oplus\bigoplus_{e=1}^N H_e,\qquad
 H(X)=H_{\rm true}\oplus\bigoplus_{e:X_e=1}H_e .
\]
A program consists of this decomposition, a linear map $A$ and target $\tau$. Size is $\dim H$. For every actual negative $Y$, require a functional $\omega_Y$ with $\omega_Y\tau=1$ and $\omega_Y A$ zero on $H(Y)$. Set
\[
 W_-=\max_{Y:f(Y)=0}\min_{\omega_Y}\|\omega_Y A\|^2 .
\]
For every positive $X$ require $A p_X=\tau$ and
$\|(I-\Pi_{H(X)})p_X\|^2\le\kappa/W_-$.
Here $\Pi$ denotes orthogonal projection. The minima exist by finite-dimensional least squares and $W_->0$ by pairing with a target solution. The norm of the available part of $p_X$ is unrestricted. At $\kappa=0$ this is exact acceptance.

We specify the maximum because \cite[Definitions~3.4 and 3.6]{J} uses notation introduced for exact rejection. We follow the explanation after Definition~3.6, taking the maximum over $f^{-1}(0)$. Including every exactly rejected positive too would force exact acceptance. Indeed a negative witness at that same positive would give $1\le\sqrt{W_-}\sqrt{\kappa/W_-}<1$. For a concrete distinction take $A=I$, $\tau=(1,1/2)$ and make the first coordinate available on input one, the second never. The minimum squared negative norms at zero and one are $4/5$ and $4$. The positive off-space cost is $1/4$. The products under the two conventions are $1/5$ and $1$.

\paragraph{Two errors.}
Take any lists of positive rows $X$ and negative columns $Y$, allowing repetitions. A table $B_e$ must vanish outside $X_e=1,Y_e=0$. Let
\[
 s=\sum_e\rk_{\R}B_e,\qquad \Theta=\sum_e B_e,\qquad E=J-\Theta
\]
where $J$ is all ones. Pointwise error means $|E_{XY}|\le\eps$. Factored error means $E_{XY}=\ip{u_X}{v_Y}$ with $\max_X\|u_X\|\max_Y\|v_Y\|\le\eps$. The latter implies the former. The $B_e$ can have either sign and unbounded entries.

\begin{lemma}[Witness pairing, after Jeffery]\label{pair}
A program as above gives $s\le\dim H$ with factored error $\eps=\sqrt\kappa$ on every such rectangle.
\end{lemma}
\begin{proof}
Represent an optimal $\omega_Y A$ by $v_Y$. Pair the components of $p_X$ and $v_Y$ in $H_e$ and multiply by $X_e(1-Y_e)$. This costs rank at most $\dim H_e$ because the two masks act on separate sides. The available part pairs to $\Theta$ since $v_Y$ kills $H_{\rm true}$ and every available space of $Y$. The full pairing is one. The remainder uses $u_X=(I-\Pi_{H(X)})p_X$, including $H_{\rm false}$. The two norm bounds give the result.
\end{proof}

\section{A rank test with two masks}\label{lift}

Take $m$ bits $z$ and local violation indicators $M_j(z)$. A row specifies $(\alpha_i,r_i)$ and a column specifies $(y_i,t_i)$ independently at every $i$, with $\alpha_i,y_i\in\F_2^b$ and $r_i,t_i\in\F_2$. Set
\[
 q=2^b\ge2,\qquad z_i=\alpha_i\cdot y_i+r_i+t_i\pmod 2,\qquad
 D=q^m,\quad R=(2q)^m .
\]
Use all $R$ rows and $R$ columns. A function of $z$ also denotes its lifted matrix. Each summand $B_e$ must be supported on a fixed violation $M_{j(e)}$. In applications the conflict at position $e$ implies this violation. Some violations can have many positions. Products denoted by $\circ$ are entrywise. Matrix pairings are Frobenius inner products.

Write $\chi_S=(-1)^{\sum_{i\in S} z_i}$, $S^c=[m]\setminus S$ and $C=\chi_{[m]}$. Let $P=\sum_S c_S\chi_S$ with $c_\emptyset=1$. Suppose the Fourier coefficients of $PM_j$ vanish in orders $<h$ for every $j$, where $1\le h\le m$. Put
\[
 \beta=\sum_{\ell=h}^m \binom m\ell q^{-\ell}.
 \qquad
 \text{If } a=\frac{\mathrm e m}{qh}\le\tfrac12,\quad \beta\le2 a^h .
\]
The bound follows by $\binom m\ell\le(\mathrm e m/\ell)^\ell$ and a geometric sum.

\begin{theorem}[Two-sided masks]\label{liftthm}
With these hypotheses the following two bounds hold.
\begin{enumerate}
\item If $|c_S|\le q^{|S|/2}$ and $\|E\|_*\le\eps R$, where $\|\cdot\|_*$ is the sum of singular values, then $s\beta\ge1-\eps$. Factored error $\eps$ suffices.
\item Suppose $P(z)=2^m\mu(z)$ for a signed mass-one function with $V=\sum_z|\mu(z)|$. At pointwise error $\eps<1/V$,
\[
                 s\sqrt{\beta}\ \ge\ \frac{1-\eps V}{2(1+\eps)V}.
\]
\end{enumerate}
\end{theorem}

\subsection{Orthogonality and the rank budget}

For each $A\subseteq[m]$, the mask block on the row side consists of the functions
$g(\alpha)(-1)^{\sum_{i\in A}r_i}$, with the analogous definition on columns using $y,t$. The blocks are orthogonal. The matrix $\chi_A$ maps the column block $A$ into the row block $A$ and vanishes on the other blocks. For instance, at one coordinate the constant matrix sees the sum of the two mask entries while the character sees their difference. The remaining matrix on the labels in the latter case is the $q$ by $q$ Walsh matrix, with orthogonal rows of squared length $q$. Tensoring gives
\[
 \rk\chi_A=q^{|A|},\quad
 \|\chi_A\|_{\op}=R q^{-|A|/2},\qquad
 CC^\top=(R^2/D)P_0
\]
where $P_0$ projects onto the full row mask block, of dimension $D$. A sum of matrices acting on distinct pairs of matching blocks has operator norm the maximum of the block norms.

Put $W=C\circ P=\sum_S c_S\chi_{S^c}$ and $T=W\circ\Theta$. Multiplying $PM_j$ by $C$ complements every index, so $\rk(W\circ M_j)\le D\beta$. The rank of an entrywise product is at most the product of the ranks, by expanding into rank-one terms. As $B_e=M_{j(e)}\circ B_e$, this gives
\[
     \rk T\le sD\beta .
\]
Let $\Pi$ project onto the column space of $P_0T$, and set $Q=P_0-\Pi$, $\rho=\rk(\Pi)/D$. Thus $\rho\le s\beta$, $QT=0$, and $\ip{C}{T}=\ip{\Pi C}{T}$. Projecting \emph{after} taking the sum allows arbitrary cancellations.

\subsection{The error estimate}

We use two elementary norm bounds. For a matrix $B$ of rank $k$,
\begin{equation}\label{schur}
 \|A\circ B\|_{\op}\le\|A\|_{\op}\sqrt{k}\,\max_{ij}|B_{ij}|,
 \qquad |\ip{A}{B}|\le\|A\|_{\op}\|B\|_* .
\end{equation}
The second follows by singular value decomposition. For the first, pair $A$ with $\operatorname{diag}(u) B\operatorname{diag}(v)$ for unit vectors $u,v$. This matrix has rank at most $k$ and Frobenius norm at most $\max|B_{ij}|$, hence nuclear norm at most $\sqrt k\max|B_{ij}|$. Also $\|UV^\top\|_*\le\|U\|_F\|V\|_F$ by summing rank-one column products and applying Cauchy--Schwarz. This gives the stated nuclear norm bound for a factored error.

For $L=Q$ or $\Pi$, the matrix $LC$ is still supported on the full block on both sides. Entrywise multiplication by $\chi_{S^c}$ moves it to block $S$ on both sides. Indeed the full parity in $r$ times the parity on $S^c$ leaves precisely the parity on $S$, and the same holds for $t$. Consequently for any collection $\mathcal A$,
\begin{equation}\label{max}
 \left\|LC\circ\sum_{S\in\mathcal A} c_S\chi_{S^c}\right\|_{\op}
 \le R \max_{S\in\mathcal A}|c_S| q^{-|S|/2}.
\end{equation}
Here \eqref{schur} on one block costs $q^{(m-|S|)/2}$ and $\|LC\|_{\op}\le R/\sqrt D$. An empty collection contributes zero. The maximum in \eqref{max} is why the extra mask bits are useful.

\begin{proof}[Proof of Theorem~\ref{liftthm}]
For part~1, only $S=\emptyset$ contributes to $\ip{QC}{W}$. Since $QT=0$,
\[
 (1-\rho)R^2=\ip{QC}{C}=\ip{QC}{W}=\ip{QC\circ W}{E}
 \le R\|E\|_*\le\eps R^2 .
\]
This proves the claim without any control of the absolute mass of $P$.

For part~2, $z$ is uniform over the rectangle and $|c_S|\le V$. Thus
\[
 (1-\eps V)R^2\le\ip{P}{\Theta}=\ip{C}{T}=\ip{\Pi C}{T}.
\]
In particular $\rho>0$. Split $W=W_l+W_u$ at $k=\lfloor\log_q(1/\rho)\rfloor$, using $|S|\le k$ in $W_l$. This cutoff is at most $m$. On the low orders the block norms give $\|W_l\|_{\op}\le VRq^{k/2}/\sqrt D$. Use $\rk\Theta\le s$, $|\Theta_{ij}|\le1+\eps$ and $\|\Pi C\|_*\le\rho R\sqrt D$ to obtain
\[
 |\ip{\Pi C}{W_l\circ\Theta}|\le
 (1+\eps)V R^2\sqrt s\,\rho q^{k/2}.
\]
On the high orders move the multiplier to the other side. Equation~\eqref{max} and $\|\Theta\|_*\le(1+\eps)R\sqrt s$ give
\[
 |\ip{\Pi C\circ W_u}{\Theta}|\le
 (1+\eps)V R^2\sqrt s\,q^{-(k+1)/2}.
\]
Both $\rho q^{k/2}$ and $q^{-(k+1)/2}$ are at most $\sqrt\rho$. Add the bounds and use $\rho\le s\beta$.
\end{proof}

\paragraph{How to supply the coefficients.}
Any linear functional $\mathcal L$ on real functions on the bit cube with $\mathcal L(1)=1$ gives $c_S=\mathcal L(\chi_S)$. By Walsh orthogonality the coefficient of $PM_j$ at $A$ is $\mathcal L(M_j\chi_A)$. Thus it suffices to make these local moments zero for $|A|<h$. For part~2 we take $\mathcal L(g)=\sum_z\mu(z)g(z)$. In part~1 the values on high orders may come from an extension of a locally consistent rule.

\section{An exponential gap for linear equations}\label{eqs}

We use the classical Tseitin contradiction. A connected graph has $v$ vertices, $m$ edges and bits $z_e$ on edges. Assign each vertex a charge $b_u\in\F_2$, with one charge one and all others zero. Ask that
\[
        \bigoplus_{e\ni u} z_e=b_u\quad\text{for every }u .
\]
Summing counts each edge twice and gives $0=1$. Let $M_u$ indicate failure of the equation at $u$.

\paragraph{Choice of graphs.}
Use the eight-neighbour graphs on $(\mathbb Z/k\mathbb Z)^2$ of \cite[Section~8, Theorem~8.2]{HLW}. Equivalently take one undirected edge for each point and each of the four maps
$(x,y)\mapsto (x+2y+j,y),(x,y+2x+j)$ with $j=0,1$. Keep parallel edges distinct and delete loops. Before deleting loops the adjacency eigenvalue bound off the constants is $5\sqrt 2$. For a set $U$ of at most $v/2$ vertices, evaluating the Laplacian on its indicator minus its mean gives
\[
 |\partial U|\ge(8-5\sqrt 2)|U|(1-|U|/v)\ge |U|/3 .
\]
Loops never cross a cut. Thus $v=k^2$, $v-1\le m\le4v$ and degrees are at most eight.

\paragraph{The local rule.}
For a cut $S=\partial U$ with $|U|<v/2$ put $c_S=(-1)^{\sum_{u\in U}b_u}$. Take $c_S=0$ on balanced cuts and noncuts. This is well-defined because connectedness makes the two complementary sides the only choices. In particular $c_\emptyset=1$. Let $h=\lfloor v/12\rfloor$. For $|S|<h$,
\[
           c_{S\triangle\partial\{u\}}=(-1)^{b_u}c_S .
\]
Indeed a noncut stays a noncut. For a cut the smaller side has size at most $3|S|<v/4$, so toggling $u$ keeps it the smaller side for $v>4$. Since $M_u=(1-(-1)^{b_u}\chi_{\partial\{u\}})/2$, this proves the required cancellation. This is the familiar small-cut consistency underlying exact Tseitin bounds \cite{PR17,PR18}.

\paragraph{The total function.}
Fix $q=1024$. Introduce independent binary unknowns $U_{e,\alpha,r}$ for all edges and labels. For each vertex $u$ and each tuple of incident labels include one selectable equation
\[
                     \bigoplus_{e\ni u} U_{e,\alpha_e,r_e}=b_u .
\]
The input bit for that tuple says whether to impose the equation. Let the function be one exactly when the selected equations are inconsistent. There are $N_0=\sum_u(2q)^{\deg(u)}=\Theta(v)$ bits and $2qm=O(v)$ unknowns. Gaussian elimination gives the exact span program over $\F_2$ described in the introduction.

Each row chooses a global label per edge and enables the corresponding tuple at every vertex. The resulting equations sum to a contradiction. Each column enables all tuples satisfied by the assignment $U_{e,\alpha,r}=\alpha\cdot y_e+r+t_e$. Hence it gives a negative input. At a conflict the selected tuple fails, exactly $M_u=1$. Repeated column inputs are harmless. For all sufficiently large $v$, $\mathrm e m/(qh)<1/2$. By Lemma~\ref{pair} and Theorem~\ref{liftthm}, size is at least $(1-\sqrt\kappa)2^{h-1}$. This proves part~1 of Theorem~\ref{main}. Use $k$ a power of two and pad by ignored bits to the next length, always using the largest fitting member. The unpadded length is then $\Theta(N)$. Here and below finitely many smaller lengths may use a literal.

\subsection{The dense ternary problem}

In $\mathrm{3Xor\text{-}Sat}_n$, the $2n^3$ bits select equations on ordered triples of $n$ variables, with either right-hand side. Output one means inconsistency \cite[Section~1.1]{GKRS}. Embed the sparse instance using $O(v)$ variables. Replace a selected equation on $d\ge4$ unknowns by a chain of ternary equations. First set $w_2=u_1+u_2$, then $w_j=w_{j-1}+u_j$ through $j=d-2$, and impose $w_{d-2}+u_{d-1}+u_d=b$. Use fresh auxiliaries for every equation. For a binary equation use $u_1+p+q'=b$ and $u_2+p+q'=0$ with fresh $p,q'$. A unary equation uses the variable three times. Enable the entire chain by the original bit and set unused positions to zero. At large $k$ the graph is connected with more than two vertices, so different vertices have different incident edge sets and no two unsplit triples coincide. The projection preserves inconsistency in both directions.

A program for the dense function restricts by grouping spaces controlled by the same bit and putting unused spaces into $H_{\rm false}$. Negative witness maxima can only decrease. Taking the largest dyadic $k$ with a fixed constant times $k^2$ at most $n$ proves the $\Omega(n)$ log-size lower bound. Conversely, for each of $2^n$ assignments take the OR of the bits of equations it violates. Inconsistency is the AND of these clauses. Use one path with one step per clause and parallel copies of that step for its literals, as in the introduction. This costs at most $2^n\,2n^3$ vectors, giving the matching bound.

\subsection{The quantum space comparison}

Jeffery's phase estimation model estimates the weight at phase zero for a fixed unitary times the input phase oracle, and tests it against a threshold by amplitude estimation. The algorithm must work at all larger precisions too. Monotonicity requires the projection of the start state onto the $+1$ eigenspace of the product to lie in the $+1$ eigenspace of the oracle. We use exactly \cite[Definitions~5.12--5.13]{J}, including the restriction on the amplitude estimation parameter.

Here is the size implication of \cite[Theorem~5.14]{J} in the normalization we need. Let $K$ be the fixed space of the input-independent unitary, $\psi$ the start vector, and $H(X)$ the span of query basis states addressing ones. By monotonicity the zero-phase projection of $\psi$ lies in $H(X)^\perp$, hence also in $K$. Conversely $K\cap H(X)^\perp$ consists of fixed vectors of the product. Thus that projection equals $w_X=\Pi_{K\cap H(X)^\perp}\psi$. Write $g(X)=\|w_X\|^2$. For completeness we derive the gap using the zero-estimate formula of \cite[Claim~5.24]{J}. Write $T'$ for the inner phase precision and $M'$ for the outer amplitude precision. At fixed input, the inner zero probability $p=\sin^2\theta$, $0\le\theta\le\pi/2$, tends to $g(X)$ as $T'\to\infty$. Each nonzero phase contributes a squared geometric average tending to zero. On positives $p\le\delta$, the threshold, since otherwise taking $M'$ arbitrarily large would estimate above threshold with probability tending to one. Indeed outside any fixed angular neighbourhood of the two phases $\pm2\theta$ each phase-estimation bin has probability $O(1/(M')^2)$ by the geometric sum, and there are $M'$ bins.

On negatives take $M'=M$, the prescribed minimum. A zero estimate would be an error. Its probability is $\sin^2(M\theta)/(M^2\sin^2\theta)$, with value one at zero. Thus $M\ge2$ and $M\theta>\pi/2$, since otherwise this probability is at least $4/\pi^2>1/3$. Taking $T'$ to infinity yields
\[
  g(Y)\ge \sin^2(\pi/(2M))\ge 2/M^2,\qquad
  g(X)\le\delta\le 1/M^2
\]
for negatives $Y$ and positives $X$. The second inequality for $g(Y)$ uses concavity of sine on $[0,\pi/4]$. The last bound is part of Definition~5.12 and also holds at threshold zero. Thus $\kappa=1/2$ suffices for the reduction.

Take $A=\Pi_K$ and target $\Pi_K\psi$. The negative functional given by $w_Y/g(Y)$ has squared norm $1/g(Y)$ and kills $A H(Y)$. On a positive input the target minus $w_X$ belongs to $A H(X)$, since its orthogonal complement inside $K$ is $K\cap H(X)^\perp$. Add $w_X$ to an available preimage. This gives the target with off-space cost $g(X)$. Regard complex vectors as real vectors of twice the dimension, using the real part of the inner product. Thus space $S$ gives a real program of size at most $2^{S+1}$. This proves both restricted lower bounds.

For comparison, ordinary unitary space in \cite[Section~2]{J} counts qubits plus the logarithm of the number of steps. Both inconsistency predicates compare the ranks of the selected coefficient and augmented matrices, with unselected rows zeroed. Here are details giving depth $O(\log^2 N)$ in the nonuniform model, where $N$ denotes the input length. For each rank threshold $j$ test determinants of $UAV$ with independent uniform binary matrices $U,V$ of outer dimensions $j$ and inner dimensions matching the rectangular matrix $A$. Below rank $j$ all tests fail. Otherwise $AV$ has $j$ independent columns with probability at least $\prod_{i=1}^j(1-2^{-i})\ge1/4$ by exposing columns, and the same bound applies to the restriction of $U$ to their span. The product bound follows by separating the first factor and using $\prod_{i\ge2}(1-2^{-i})\ge1-\sum_{i\ge2}2^{-i}$. For each threshold fix $O(N)$ tests. A union bound over the $2^N$ inputs, both matrices and all thresholds gives choices working everywhere. Binary matrix products, the determinant circuit of Berkowitz \cite{B} over $\F_2$ and balanced ORs give the stated bounded fan-in depth.

Recursively XOR a gate's output into a target by computing its children into clean bits, applying the gate reversibly and undoing both children. Depth $d$ uses $O(d+\log N)$ qubits and $O(4^d)$ steps up to polynomial address overhead. At a leaf, Hadamards around a phase query toggling between address zero and the required address according to the target bit implement the XOR, uncomputing the address. The oracle fixes address zero. This proves the claimed exact unrestricted bounds, including the step counter, and finishes Corollary~\ref{quantum}.

\section{Linear-size monotone circuits}\label{peb}

\paragraph{A common circuit.}
Draw a finite acyclic graph from a distinguished root toward its dependencies. Each vertex has at most two ordered children. A bit assignment has the following local violations. The extra root test fails if the root is zero. A vertex test fails if its bit is one and all its children are zero, including the case of a one at a terminal. Some test fails by following ones from the root.

Give each vertex $L$ labels. Each vertex test has an input position for every tuple of its own and its children's labels. The extra test has one position per root label. Process vertices from terminals upward. For a fixed own label OR over the tuples with that label, taking the AND of the position and the child entries at the indicated labels. At a terminal use the position itself. At the top OR over the AND of the extra position and the root entry with that label. Each tuple costs at most two binary ANDs and one amortized OR. Thus the number of gates is at most three times the number of positions.

A \emph{global word} selects one label per vertex and enables the corresponding position at each test. It is accepted. For a negative column assign a bit to every vertex-label pair and include exactly the positions avoiding their violations. Every true entry then has bit zero, by induction. At the root the extra test requires bit one, so the input is rejected. With $L=2q$ use the row labels and column bits of Section~\ref{lift}. Every conflict implies the corresponding violation. On some graphs the circuit also accepts inputs without a global word. For example, let two children of the root both depend on a single terminal. Force one child to use terminal label red, the other blue, and enable both terminal positions. Both requests succeed, while no one label meets them together.

\paragraph{A hard dependency graph.}
We use the classical pebbling theorem of Paul, Tarjan and Celoni and the explicit construction in \cite[Section~7, Theorem~7.1]{N}, see also \cite[Theorem~4.6]{dRM}. With edges reversed into our convention there are polynomial-time constructible graphs of $m$ vertices, one root and at most two children for which reaching the root from empty takes $\Omega(m/\log m)$ simultaneous black pebbles. A placement requires its children present, and deletion is free. Reaching the root suffices since the other pebbles can then be removed. The stronger black-white lower bound in the cited theorem suffices.

For clarity on uniformity one can take the graphs $\Xi(i)$ in \cite[Definition~7.2]{N} with the explicit binary superconcentrators of Corollary~5.17 there, joining the sinks by a binary tree. Then $m=\Theta(i2^i)$ and reaching the new root requires visiting every former sink. Removing all pebbles after visiting them and restricting to $\Xi(i)$ gives an empty-to-empty play visiting all its sinks. Lemma~7.4 there, with $M(i)=2^i$, requires at least $2^i$ pebbles. Thus one may use budget $p=2^i-1$, $h=p-2$, for large $i$.

\paragraph{From a pebbling budget to moments.}
We give the argument of \cite[Lemma~4.2]{dRM} in the form needed here. On bit variables $b_v=1-z_v$ define a linear functional on the multilinear monomial basis. Set
\[
 \mathcal L\left(\prod_{v\in A} b_v\right)
 =\mathbf 1[\text{configuration }A\text{ is reachable from empty with at most }p
 \text{ pebbles}]
\]
where now a deletion, like a placement, requires all children. Over-budget configurations have value zero. The empty configuration has value one and any configuration containing the root has value zero. A legal toggle within budget preserves reachability in both directions.

The extra violation is $b_{\rm root}$ and the others are $(1-b_v)\prod_{u\text{ child of }v} b_u$. Multiply by a monomial on fewer than $h$ variables, reducing $b^2=b$. The extra violation still gives zero under $\mathcal L$. In the other cases a repeated $b_v$ gives zero identically, or the two terms differ by a legal toggle. At most $h-1+3=p$ vertices occur. Expanding $\chi_S=\prod_{v\in S}(2b_v-1)$ now gives both the cancellation and $|c_S|\le3^{|S|}$.

Choose $q$ the least power of two at least $\max(16, 8m/h)$, so $q=\Theta(\log m)$ and $\beta\le2^{1-h}$. By Theorem~\ref{liftthm} and Lemma~\ref{pair}, already on the global words and these negative columns,
\[
 \log_2 \dim H\ge h-1+\log_2(1-\sqrt\kappa).
\]
There are at most $m(2q)^3+2q$ positions. Pad to that length and then to intervening lengths as in Section~\ref{eqs}. The upper lengths have bounded successive ratios and grow as $\Theta(m\log^3 m)$. The graph, labels, positions and binary gates can be enumerated in polynomial time. This proves part~2 of Theorem~\ref{main}. The same reasoning with any smaller budget excluding the root will be useful below.

\section{What pointwise error permits}\label{weak}

\begin{proposition}\label{ceiling}
For any nonconstant monotone function on $N$ bits, even on a promise, and fixed $0<\eps<1$, the full conflict relation has pointwise cost $s\le 2^{O_\eps(\sqrt N)}$.
\end{proposition}
\begin{proof}
Write $\Delta_e=X_e(1-Y_e)$ and $t=\sum_e\Delta_e$. Every required pair has $1\le t\le N$. For $N\ge2$ use the Chebyshev polynomial
\[
 p(t)=1-\frac{T_d((N+1-2t)/(N-1))}{T_d((N+1)/(N-1))}.
\]
It vanishes at zero and is within $\eps/2$ of one on $[1,N]$ for $d=\lceil\sqrt N\log(4/\eps)\rceil$ with natural log. Indeed $T_d(\cos\theta)=\cos(d\theta)$, $T_d(\cosh u)=\cosh(du)$ and $\operatorname{arcosh}((N+1)/(N-1))=2\operatorname{artanh}(1/\sqrt N)\ge2/\sqrt N$.

Expand in the $\Delta_e$. The affine argument has coefficient absolute sum at most seven. By $T_{j+1}=2xT_j-T_{j-1}$ the coefficient absolute sum $L$ of $p$ is at most $1+15^d$. Every remaining monomial is nonempty and rank at most one, supported at any of its factors. Sample monomials with probabilities proportional to their absolute coefficients and return their value times $L$ and the coefficient sign. The average of $K$ independent samples has expectation $p(t)$. Hoeffding's inequality bounds the probability of deviation above $\eps/2$ at a fixed pair by $2\exp(-K\eps^2/(8L^2))$. There are at most $4^N$ pairs, so some $K=O(NL^2/\eps^2)$ samples work simultaneously. Assign each sampled term to its first factor. The case $N=1$ is immediate.
\end{proof}

For any test matrix $A$ with entries bounded by one, $A\circ\Theta$ approximates $A$ to additive error $\eps$ and has rank at most $s\max_e\rk(A\circ\Delta_e)$ since $B_e=\Delta_e\circ B_e$. Thus the ratio in \cite[Theorem~5.4]{J} has the same ceiling at fixed positive error, including for any choice of sign function in its pattern matrix application. This obstruction disappears at zero error. It explains why we used the witness factors from the proof of that theorem.

\subsection{A signed law for layered paths}\label{paths}

Consider $H+1$ boundary layers of $w$ vertices each. Between successive layers, each start has its own binary routing tree with a route to each possible destination. A forwarding leaf can have one child. Intermediate vertices are private to the start, and different starts can merge only at the destination layer. The distinguished root is vertex zero of layer zero. Use the local violations of Section~\ref{peb}.

\begin{lemma}\label{pathslemma}
Fix $0\le\eps<1$ and an integer $A\ge128/(1-\eps)$. If $h\le H$ and $Ah^2\le w$, there is a signed law of mass one and absolute mass $V\le1+16/A$ annihilating every violation times every function of fewer than $h$ bits.
\end{lemma}
\begin{proof}
For each $1\le t\le w$ take a uniform $t$-set $I$ of starts containing zero. Draw independent uniform permutations $\sigma_i$ for the later layers and set $\sigma_0$ to the identity. Route each $c\in I$ through $\sigma_i(c)$ in each layer. Set the union of the paths to one. Only the $t$ final vertices can violate.

Let $J=\sigma_H(0)$ and let $f$ read fewer than $h$ bits. The rerouting argument of G\"o\"os et al.\ \cite[Section~4.2, Claim~1]{G} gives
\[
              \E_t[z_{H,j} f]=t\,\E_t[\mathbf 1[J=j] f].
\]
Indeed, condition on all boundary sets. The bijections between successive active sets are independent and uniform. Composing them recovers the restrictions of the permutations to $I$, each with $(w-t)!$ extensions. One transition has no private probed bit. Fix all other bijections. The probe stays fixed, even if it reads membership of $j$, while the marked endpoint is uniform on the active final set.

Now condition instead on the permutations before drawing $I$. Every bit is zero or one membership bit of $I$, because the active routes are disjoint. The marked endpoint is fixed. A monomial requiring $s$ distinct nonzero indices has probability $(t-1)_s/(w-1)_s$ with falling factorials. Expand $f$ multilinearly. The right side therefore agrees at positive $t$ with a polynomial of degree at most $h$ with zero constant.

Interpolate to zero from the nodes $1,A j^2$ for $1\le j\le h$, using the Lagrange weights $a_t$ at zero. These scaled square nodes are standard in approximate degree \cite[Section~6.1]{BT}. The weight at one is $\prod_j(1-1/(Aj^2))^{-1}\le(1-2/A)^{-1}\le1+8/A$. Factoring differences of squares gives
\[
 |a_{Aj^2}|=\frac{2(h!)^2}{(Aj^2-1)(h-j)!(h+j)!}\le\frac4{Aj^2}.
\]
Since $\sum j^{-2}\le2$, the signed combination has the claimed absolute mass. Interpolation preserves constants and kills the required moments. No sampling with $t=0$ is involved.
\end{proof}

\section{Two costs for the same circuit}\label{grid}

Take $n=2^\lambda-1\ge3$ rows of $n$ cells, starting at row zero. Each cell except in the last row roots a private binary routing tree with $n$ leaves, splitting the interval of columns into halves as evenly as possible. Leaf $j$ forwards to cell $j$ of the next row. Use Section~\ref{peb} with root $(0,0)$ and $L=2^b-1$ labels, the nonzero binary vectors of length $b$. There are
\[
 m=n(n-1)(2n-1)+n,\qquad
 N_0=n(n-1)^2L^3+n^2(n-1)L^2+(n+1)L
\]
vertices and positions respectively. The three terms count binary, unary and one-label positions. Use either the least such $L\ge n^7$ or the least such $L\ge m^8$.

Call the original rectangle the global words versus the negative inputs obtained by assigning a bit $x_v\cdot y_v$ to each label $x_v$ at vertex $v$, for arbitrary $b$-bit vectors $y_v$. It contains the two-mask test on $q=2^{b-2}$ by taking $x_v=(\alpha,r,1)$ and $y_v=(y,1,t)$. We allow restriction and duplication of rows and columns throughout. Both preserve the rank upper budget and any given witness factorization.

\begin{theorem}\label{gridtheorem}
For fixed $0<\eps<1$, the logarithm of the minimum pointwise cost on the original rectangle lies between $\Omega_\eps(\sqrt n\log n)$ and $O_\eps(\sqrt n\log^2 n)$. The upper bound holds even for all positives containing a global word versus all negatives. On the full positive-negative relation the logarithm is at least $\Omega_\eps(n\log n)$. With factored error $\eps$, or with exact equality, the latter lower bound already holds on the original rectangle.

For $L$ chosen at $n^7$ the full pointwise bound on log cost is $\Omega_\eps(N^{1/24}\log N)$. At $m^8$ it is $\Omega_\eps(N^{1/75}\log N)$. Both statements allow padding to all lengths.
\end{theorem}

\subsection{The original rectangle}

Lemma~\ref{pathslemma} with $w=n$, $H=n-1$ and $h=\lfloor\sqrt{n/A}\rfloor$ yields the pointwise lower bound by Theorem~\ref{liftthm}(2), since $\mathrm e m/(qh)=O_\eps(n^{-9/2})$ or smaller.

For the factored bound use the pyramid of cells $(i,j)$ with $0\le j\le i<n$, with children $(i+1,j),(i+1,j+1)$. Here is a proof that $n$ black pebbles do not reach the root. Consider a play up to first placement at the root and the last transition from having an empty root-to-bottom path to having none. It must place the bottom of a previously empty path, since an internal placement requires a pebbled child on the path. At each earlier vertex of the path take the unused child and keep going in the direction of that unused edge. These $n-1$ branches are disjoint. Branches leaving to the left have distinct constant columns, those to the right have distinct constant row-minus-column values, and the two types stay on opposite sides. Each contains a pebble since its prefix is empty. Together with the bottom this exhausts $n$ pebbles. The root is still empty. Any removal restores an empty path and no placement fits, a contradiction.

Use the functional of Section~\ref{peb} with $p=n$, $h=n-2$. Pull the grid bits back to pyramid bits by setting cells outside the triangle and their private descendants to zero. In a triangular cell's tree, an interval containing both desired columns copies the parent cell bit, one containing only one copies that destination cell bit, and an empty intersection gives zero. The unique split separating the two columns carries the pyramid violation. At all other internal tests any active node has an active child, including the forwarding step. The root and bottom violations are unchanged or zero. Applying the functional after this substitution preserves the required moments since each bit reads at most one pyramid bit. The expansion bound $3^{|S|}$ still holds. Theorem~\ref{liftthm}(1) now gives the larger lower bound.

\subsection{A cheap pointwise sum when a global word is available}

We first find a violation on an arbitrary assignment of graph bits. Test the distinguished bit and return the extra violation if it is zero. Otherwise the first row is active, meaning some cell bit is one. Append an empty sentinel row. Bisect between the active left endpoint and empty right endpoint, asking the OR of the middle row and replacing the matching endpoint. No monotonicity of row activity is needed. When the rows are adjacent, find an active cell in the earlier row by OR queries on half intervals. If it is final, return its violation. Otherwise descend its private tree, reading both child bits and choosing an active child if possible. Return the first violation. At a forwarding leaf the next row is empty, so this always terminates. There are at most $d=4\lceil\log_2 n\rceil+2$ binary queries on a path, each an OR of at most $n$ bits.

For a fixed transcript the queries are fixed. To approximate an OR at weight $t$ use $p_0=0$ and the polynomial of Proposition~\ref{ceiling} with $N=n$, degree $b_0 j$, $b_0=2\lceil\sqrt n\rceil$, for $j\ge1$. Its error is at most $2\exp(-4j)\le8^{-j}$. For a desired yes or no answer put $g_j=p_j$ or $1-p_j$, respectively. Set $\Delta_0=g_0$, $\Delta_j=g_j-g_{j-1}$ thereafter. Then $\sum_{j\ge0}2^j|\Delta_j|\le1+9\sum_{j\ge1}4^{-j}=4$ uniformly. The sum without the weights and absolute values gives the exact answer indicator.

At leaf $a$ expand the product of these series, keeping only terms with sum of indices at most $B=3d+\lceil\log_2(4/\eps)\rceil$. The resulting polynomial $P_a$ has degree at most $b_0 B$ and differs from the leaf indicator by at most $4^d2^{-B}\le\eps 2^{-d}/4$. For each test $j$ put
\[
                 U_j=M_j\sum_{a:\,\text{output }j}P_a^2 .
\]
Label unused leaves arbitrarily. The exact leaf indicators give a sum of one after masking. Squaring changes the error per leaf by at most a factor three, so $|\sum U_j-1|\le\eps$ and $U_j$ is nonnegative, supported on its violation and of degree $K=O_\eps(\sqrt n\log n)$.

For each positive row fix a contained global word $x$. Given any negative $Y$, let $z_v$ be one exactly when the entry with label $x_v$ is false on $Y$. A violation implies the word's position at that test is absent on $Y$. Otherwise the true child entries would give a true parent, or the extra position would give acceptance. Set $B_e$ to $U_j(z)$ times the row indicator selecting tuple $e$ at test $j$. For any fixed vertex the $z_v$ table has at most $L$ row types. Thus after multilinearization $\rk B_e\le\sum_{i\le K}\binom mi L^i\le(1+mL)^K$. Summing over $N_0$ positions proves the upper bound. Nonnegative entries here are counted by ordinary real rank.

\subsection{A harder rectangle inside the full relation}

We use labels to distinguish copies of a physical vertex. There are $H=(n-1)/2$ pairs of transitions. Each even row carries $w=n^2$ virtual cells $(a,b')$ at physical column $b'$ with tag $a$. Copy its private tree with that tag. Leaf $c$ forwards to the next odd row at column $c$ with tag $(a,b')$. The private tree there retains both indices. Leaf $d$ forwards to $(c,d)$ in the next even row, at column $d$ with tag $c$. Thus every start has private routes to every destination until the next even boundary. There are
\[
            M=H(n^2+n^3)(2n-1)+n^2\le n^5
\]
virtual vertices and at most $n^2$ copies per physical location. Use the largest power of two $q'$ with $2n^2q'\le L$. Thus $q'=\Omega(n^5)$. Encode a tag and one of $2q'$ row labels injectively into the available labels at its location.

Turn on one encoded tuple per virtual vertex and only the extra position for the distinguished copy $(0,0)$. Every chosen entry is true by induction. A global word is impossible. The root tuple forces the labels down every branch, and for fixed $d$ the different choices of $c$ require incompatible labels at physical cell $(2,d)$. On a column assign each encoded label its two-mask bit for that virtual vertex and every unused label zero. Enable \emph{all} physical positions avoiding violations, including those mixing tags. The rejection proof of Section~\ref{peb} applies. A position which occurs in any positive tuple specifies its virtual test by its own tag. Child tags are then prescribed. Thus the violation supporting each term is fixed independently of the pair.

Apply Lemma~\ref{pathslemma} at width $n^2$, $h=\lfloor n/\sqrt A\rfloor\le H$. Now $\mathrm e M/(q'h)=O_\eps(1/n)$. Theorem~\ref{liftthm}(2) gives the desired $\Omega_\eps(n\log n)$ log cost. Finally $N_0$ is respectively $\Theta(n^{24})$ or $\Theta(n^{75})$ with bounded successive ratios. The larger domain, with the circuit unchanged, accounts for the difference in Theorem~\ref{gridtheorem}.

\section{The tree case and stable weighted sums}\label{tree}

Here is a separate application where the circuit can also sum the weights of global words exactly. Fix $h\ge2$ and refine each star in a complete tree of height $h$ and branching $D_0=128h^3$ into a balanced binary tree on its children. There are $m=2D_0^h-1$ vertices. Use the circuit of Section~\ref{peb} with $L=2q$ and $q$ the least power of two at least $m^8$. Its length is $N=\Theta(mq^3)$.

\begin{proposition}\label{treethm}
For every fixed $0\le\eps<1$ the original global words versus the two-mask negative columns require pointwise cost $\exp(\Omega_\eps((\log N)^2/\log\log N))$. This includes sums between $1/2$ and $2$ after rescaling. With positive prices the sum over global words of the products of their prices has a uniform $O(N)$ addition and multiplication circuit. Its log output is $O(N)$-Lipschitz in the sup norm on independent additive log shifts at leaves, uses and gate outputs.
\end{proposition}
\begin{proof}
Group the original levels into $g=\lfloor h/2\rfloor$ consecutive groups of at least two levels, putting any remainder in the last group. In each group independently use the interpolation weights of Lemma~\ref{pathslemma} at order $g$ with $A=\lfloor D_0^2/g^2\rfloor$. Conditional on the resulting count $t$ for that group, each boundary parent independently chooses a uniform $t$-subset of its descendants at the next boundary. Activate the root and all routes from active parents to their chosen descendants. The signed law has mass one and absolute mass at most $(1+16/A)^g=1+o(1)$. Only leaves can violate.

For a fixed leaf multiply its bit by a monomial on fewer than $g$ other bits. Some group has no queried bit strictly between its boundaries. A queried internal bit of any other group requires the route to that group's starting parent and a local event among its selected descendants. Thus in the untouched group the requirements are exactly the selections on the paths to the leaf and the queried vertices below the group, including those at its lower boundary. Conditional on the other groups' choices, these requirements have probability $\prod_u (t)_{a_u}/(D_u)_{a_u}$, where $D_u$ counts boundary descendants and $a_u$ distinct required ones at parent $u$. If other requirements fail the contribution is zero. Otherwise $1\le\sum a_u\le g$. Interpolation kills this polynomial. Theorem~\ref{liftthm}(2) applies with order $g$ for all sufficiently large $h$. Since $\log N=\Theta(h\log h)$ the claim follows. Multiply a sum in $[1/2,2]$ by $4/5$ to get error $3/5$.

For the weighted sum replace AND by multiplication and OR by addition, using prices for the positions. Child subtrees are disjoint. Each labelling contributes once and only once. In every expanded monomial from a gate, following both factors of products and one summand of sums visits at most one entry per vertex, with $O(q^2)$ local additions traversed and constantly many products per entry. The final sum costs $O(q)$. Even counting every use separately this is $O(N)$ occurrences. The log gradient of the positive polynomial in the shift factors is a convex average of monomial exponent vectors of $\ell_1$ norm $O(N)$. Integrating along the segment between shifts proves the stated bound in any fixed common log base.
\end{proof}

On the grid a shared vertex can be used at incompatible labels. The weighted calculation above relies on the absence of that sharing. The grid bounds give no such stable weighted sum and the tree bound gives no unrestricted arithmetic circuit lower bound.

\section*{Prior work and scope}

G\'al's exact algebraic tilings \cite{Gal}, the generation lower bound of Robere et al.\ \cite{RPRC}, and the Tseitin and Nullstellensatz lifts of Pitassi and Robere \cite{PR17,PR18} establish the exact precedents. In particular \cite[Theorem~7.3]{PR18} already separates characteristics exponentially. The graph budget and reachable monomials come from the pebbling literature \cite{PTC,N,dRM}. The exact case alone is not the advance here. The proof uses the block orthogonality familiar from pattern matrices \cite{S}, applied again after projecting a product with an unknown approximate sum. This second use permits an error estimate without paying for the number of characters. Theorem~\ref{liftthm} preserves the information about the residual in Jeffery's witness pairing. Proposition~\ref{ceiling} explains the limit of replacing it by a sup norm bound. The marked-path argument of \cite{G} and the interpolation nodes in \cite{BT} enter only the pointwise part. Neither is needed for Theorem~\ref{main} or Corollary~\ref{quantum}.

\section*{Proof materials and contributions}
The \repo{} contains the source, finite checks, Lean files and a statement-by-statement guide. Lean checks selected algebraic steps in the projection, rank and error arguments, local cancellation and the deductions from the rank estimates. The spectral estimates, graph constructions, asymptotic bounds, quantum comparison and complete theorems rely on written proofs. Finite tests illustrate the distinctions between models.

William Bergamo directed the investigation, developed and refined the prompts, steered the research and set the publication criteria. OpenAI Astra developed the mathematical arguments, drafted the text and produced the code and partial formalization. Separate AI reviews challenged the proofs and prior-work comparisons. No human mathematical review is reported. This preprint has not been peer reviewed.


\begin{thebibliography}{99}
\bibitem{B} S. J. Berkowitz.
\href{https://cs.uwaterloo.ca/~r5olivei/courses/2021-winter-cs487/berkowitz-paper.pdf}{On computing the determinant in small parallel time using a small number of processors}. Information Processing Letters 18 (1984), 147--150.
\bibitem{BT} M. Bun and J. Thaler.
\href{https://cs-people.bu.edu/mbun/files/adeg_survey.pdf}{Approximate degree in classical and quantum computing}. Foundations and Trends in Theoretical Computer Science 15 (2022).
\bibitem{dRM} S. F. de Rezende, O. Meir, J. Nordstr\"om, T. Pitassi, R. Robere and M. Vinyals.
\href{https://eccc.weizmann.ac.il/report/2019/186/revision/4/download/}{Lifting with simple gadgets and applications to circuit and proof complexity}. ECCC TR19-186, revision 4.
\bibitem{Gal} A. G\'al.
\href{https://www.cs.utexas.edu/~panni/charfinal.ps}{A characterization of span program size and improved lower bounds for monotone span programs}. Computational Complexity 10 (2001), 277--296.
\bibitem{G} M. G\"o\"os, A. Hollender, S. Jain, G. Maystre, W. Pires, R. Robere and R. Tao.
\href{https://eccc.weizmann.ac.il/report/2022/058/revision/3/download/}{Separations in proof complexity and TFNP}. JACM 71 (2024). Section numbering follows ECCC TR22-058, revision 3.
\bibitem{GKRS} M. G\"o\"os, P. Kamath, R. Robere and D. Sokolov.
\href{https://doi.org/10.4230/LIPIcs.ITCS.2019.38}{Adventures in monotone complexity and TFNP}. ITCS 2019, Article 38.
\bibitem{HLW} S. Hoory, N. Linial and A. Wigderson.
\href{https://www.terpconnect.umd.edu/~abarg/CQC/expander_survey.pdf}{Expander graphs and their applications}. Bulletin of the AMS 43 (2006), 439--561.
\bibitem{J} S. Jeffery.
\href{https://theoryofcomputing.org/articles/v018a011/}{Span programs and quantum space complexity}. Theory of Computing 18(11) (2022), 1--49.
\bibitem{N} J. Nordstr\"om.
\href{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf}{New wine into old wineskins. A survey of some pebbling classics with supplemental results}. Manuscript, 25 March 2015.
\bibitem{PTC} W. J. Paul, R. E. Tarjan and J. R. Celoni.
Space bounds for a game on graphs. Mathematical Systems Theory 10 (1977), 239--251.
\bibitem{PR17} T. Pitassi and R. Robere.
\href{https://www.cs.toronto.edu/~toni/Papers/rp-stoc17.pdf}{Strongly exponential lower bounds for monotone computation}. STOC 2017.
\bibitem{PR18} T. Pitassi and R. Robere.
\href{https://www.cs.toronto.edu/~toni/Papers/pr-stoc18.pdf}{Lifting Nullstellensatz to monotone span programs over any field}. STOC 2018.
\bibitem{RPRC} R. Robere, T. Pitassi, B. Rossman and S. A. Cook.
\href{https://www.cs.toronto.edu/~toni/Papers/rprc-span.pdf}{Exponential lower bounds for monotone span programs}. FOCS 2016.
\bibitem{S} A. A. Sherstov.
\href{https://arxiv.org/abs/0906.4291}{The pattern matrix method}. SIAM Journal on Computing 40 (2011), 1969--2000.
\end{thebibliography}
\end{document}